\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Maximal dimensions under global quasisymmetric mappings},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Quasisymmetric mappings, upper box dimension, Assouad dimension, packing dimension}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[0]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Maximal dimensions under quasisymmetric mappings]{Maximal dimensions under global quasisymmetric mappings}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\Bdim}{\overline{\dim}_{\mathrm B}}
\newcommand{\Adim}{\dim_{\mathrm A}}
\newcommand{\Pdim}{\dim_{\mathrm P}}
\begin{document}
\begin{abstract}
For every $n\ge1$, every bounded set of positive upper box dimension and every set of positive Assouad dimension in $\mathbb R^n$ have supremum $n$ for their respective dimension under global quasisymmetric self-homeomorphisms. We obtain the same conclusion for packing dimension of closed sets, together with quantitative dimension lower bounds under a common quasisymmetry control depending only on the desired precision and the initial dimension lower bound.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Dimension and distortion questions in geometric function theory concern the interaction between controlled changes of coordinates and small-scale covering complexity. In the plane, Astala's sharp area-distortion theorem \cite{Astala} is a landmark in understanding how quasiconformal distortion controls fractal dimension. Tyson's survey \cite{Tyson} discusses the development from higher integrability and Hausdorff dimension to finer notions such as Assouad dimension. The problem considered here differs from a fixed-distortion estimate: we ask how large a dimension can become by varying the global quasisymmetric map, with quantitative control for each desired precision.

For a bounded nonempty subset $E\subset\mathbb R^n$, let
\[
 \Bdim E=\limsup_{r\downarrow0}\frac{\log N_r(E)}{\log(1/r)}
\]
denote its upper box dimension, where $N_r$ is the number of radius-$r$ balls needed to cover the set. Its (full) Assouad dimension $\Adim E$ is the infimum of $t\ge0$ for which there exists $C<\infty$ with $N_r(E\cap B(x,R))\le C(R/r)^t$ for all $x\in E$, $0<r<R$; this definition is also used for unbounded $E$. Write $\Pdim E$ for packing dimension. All these dimensions are at most $n$.

A global quasisymmetric homeomorphism is a homeomorphism $f:\mathbb R^n\to\mathbb R^n$ for which there is an increasing control homeomorphism $\eta:[0,\infty)\to[0,\infty)$ such that for every triple of distinct points,
\[
 \frac{|f(x)-f(y)|}{|f(x)-f(z)|}\le
                   \eta\left(\frac{|x-y|}{|x-z|}\right).
\]
The distinction between arbitrary metric images and global self-homeomorphisms is crucial. Snowflaking a metric can raise positive dimensions, but need not give an ambient Euclidean map.

Bishop \cite[Theorem 1.1]{Bishop} proves that for compact sets of positive Hausdorff dimension in $\mathbb R^n$, the supremum of their Hausdorff dimension under global quasisymmetric homeomorphisms is $n$. In particular this implies the same supremum for the larger dimensions on such sets. The finite separated-cube organization and doubling-measure method in that work are an important precedent. Tyson \cite[Question 5.6]{Tyson} asks whether positive upper box or full Assouad dimension of a closed subset, without positive Hausdorff dimension, is enough to give the corresponding ambient supremum $n$. Following \cite[Section~1.1]{Tyson}, upper box dimension is taken for bounded sets. We prove both assertions, including sets that need have no positive Hausdorff-dimensional subset, and extend the construction to packing dimension.

The difficulty for upper box dimension is that large covering counts need occur only along selected absolute scales; for Assouad dimension the information may instead be concentrated in unrelated balls at selected relative scales. Neither case permits one to presume a positive Hausdorff-dimensional subset. The first theorem settles the ambient supremum in these cases, and the quantitative theorem estimates how far a single image dimension lies below the ambient dimension in terms of a positive lower bound on the input dimension. It also includes the specified packing-dimensional class.

\begin{theorem}\label{main}
For each of the following cases, if the indicated dimension $D(E)$ is positive, then
\[
 \sup_{f:\mathbb R^n\to\mathbb R^n\;\mathrm{quasisymmetric\ homeomorphism}}
                           D(f(E))=n:
\]
\begin{enumerate}
\item $D=\Bdim$ and $E$ is any bounded subset of $\mathbb R^n$;
\item $D=\Adim$ and $E$ is any subset, bounded or unbounded;
\item $D=\Pdim$ and $E$ is closed, or contains a compact subset of positive packing dimension.
\end{enumerate}
For $n=1$ the maps may be chosen increasing.
\end{theorem}

A quantitative statement gives the dependence of the distortion control on a fixed positive lower bound for the original dimension.

\begin{theorem}\label{quant}
Fix $0<s<D(E)$ in the respective cases above, where in the packing case a closed set or its specified compact subset has dimension greater than $s$. Choose an integer base $m\ge2$ such that
\[
 \sigma=s-\frac{n\log2}{\log m}>0,\qquad
 \kappa=\frac{\log8}{\log m}.
\]
For any $0<\alpha<1$ in the upper box case, and with the parameter $\alpha=0$ in the Assouad and packing estimates, there is a global quasisymmetric homeomorphism $f$ with
\begin{equation}\label{target}
 D(f(E))\ge D_\alpha:=\left(\frac1n+\frac{\kappa+\alpha}{\sigma}\right)^{-1}.
\end{equation}
Its control may be chosen depending only on $n,m,\alpha$, with only $n,m$ needed in the Assouad (bounded or unbounded) and packing cases.
\end{theorem}

For unbounded Assouad sets the same control follows by the inversion conjugation in Section~\ref{sec:boxassouad}. For $n=1$ the ambient maps preserve the real axis.

\begin{corollary}\label{spectra}
For any bounded subset, the analogous supremum is $n$ for quasi-Assouad dimension and for every fixed regularized Assouad spectrum when the respective dimension is positive. A single choice of global map giving upper box dimension at least $t<n$ also gives this lower bound simultaneously for all these dimensions.
\end{corollary}

Section~\ref{sec:tree} constructs separated image cells by parity pruning and target scales determined by surviving descendant counts. Section~\ref{sec:bounds} derives the dimension estimates from these finite tests. Sections~\ref{sec:boxassouad} and~\ref{sec:packing} assemble infinitely many tests into a single global map: the upper box construction amplifies absolute scales once using a radial power map, while the Assouad and packing constructions use relative scales and recursive local density, respectively. Section~\ref{sec:completion} completes the supremum and spectrum conclusions.

\section{A uniform ambient transformation of finite point sets}\label{sec:tree}
All cubes are axis-aligned closed Euclidean cubes. Their core means their concentric cube of relative side length $4/5$.

\begin{lemma}\label{tree}
Let $Q$ have side length $l>0$ and suppose its core contains $N\ge1$ points with mutual distances at least $r>0$. Fix a base $m\ge2$ and an integer $h\ge1$ so that $\sqrt n(4l/5)m^{-h}<r$. There is a global quasisymmetric homeomorphism, the identity outside $Q$ and near its boundary, that retains $S$ of these points with
\begin{equation}\label{finite}
 S\ge N2^{-nh},\qquad
 |f(x)-f(y)|\ge l8^{-h}S^{-1/n}\quad(x\ne y\text{ retained}).
\end{equation}
More precisely, every retained point lies in the interior of a final source support cube on a neighborhood of which the map is a positive similarity, and the distance bound in \eqref{finite} holds for the entire corresponding target support cubes. The quasisymmetry control depends only on $n$ and $m$ (independently of $N,l,r,h$). For $n=1$ the map is increasing and is the restriction of a uniformly quasiconformal planar map preserving the real axis.
\end{lemma}

\subsection{Pruning the source tree}
Subdivide the core into $m^n$ equal subcubes, repeatedly to depth $h$. Assign points on boundaries to a single mesh cube at each stage by a fixed address rule. The choice of $h$ makes the diameter of a depth-$h$ cube strictly below $r$, so each nonempty terminal cube contains one sample point. Ignore empty cubes. Associate with every nonempty core cube its support cube, the concentric enlargement by the factor $5/4$; for the root this is exactly $Q$.

At every parent retain children from only one of the $2^n$ coordinate-wise parity classes of the child grid. Any two distinct such retained children have centers differing by at least two subgrid side lengths in some coordinate, while the support cubes have side $5/4$ subgrid lengths. Thus their support cubes are strictly disjoint. Each is strictly inside its parent's support cube: the enlargement at a child face adds one eighth of the child core side, smaller than the one eighth of the parent core side available at the outer boundary. The unique terminal sample point lies strictly inside its support even if it is on its core boundary.

Define $S_v$ to be the maximum number of leaves surviving this pruning rule below node $v$. Its value is one at a leaf, and at other nodes it satisfies the exact recurrence
\[
 S_v=\max_c\sum_{u:\,c(u)=c}S_u ,
\]
where $u$ ranges over nonempty immediate children and $c(u)$ denotes the parity vector. Choose a maximizing class at each node. The root value $S$ is the number of retained points.

Let $p$ be any probability distribution on the nonempty children of $v$, let $U$ be a random child with law $p$, and let $H_p(U)$ denote its Shannon entropy with natural logarithms. The elementary Gibbs identity for positive weights $a_u$,
\[
 \log\sum_u a_u=\max_p\{H_p(U)+\E_p\log a_U\},
\]
follows by subtracting the objective from the left side, obtaining the nonnegative relative entropy with respect to the probability proportional to $a_u$. Applying it inside each parity class and then maximizing over the class gives
\begin{equation}\label{entropy}
 \log S_v=\max_p\{H_p(U)-H_p(c(U))+\E_p\log S_U\}.
\end{equation}
Indeed $H_p(U)-H_p(c(U))$ is the conditional entropy of the child given its parity class, so the objective for a distribution on all children is a convex combination of within-class objectives. The maximum is achieved by concentrating in a maximizing class with Gibbs weights there.

Use at every nonzero-mass node the conditional probabilities of any given leaf distribution $\mu$ on the original tree. Multiplying the inequality of \eqref{entropy} by the node arrival probability $\mu(v)$ and summing telescopes the expected child log-counts, leaving
\[
 \log S\ge H(\mu)-\sum_{v\text{ nonterminal}}\mu(v)H_{\mu}(c\mid v).
\]
The telescoping of entropies is the chain rule for address distributions, which follows by writing each positive leaf probability as the product of its conditional child probabilities and summing the negative log-probabilities. Every level of the tree's arrival probabilities sums to one, and each conditional parity entropy is at most $n\log2$. Taking $\mu$ uniform on the $N$ sample leaves gives $\log S\ge\log N-nh\log2$, proving the count bound in \eqref{finite}.

\subsection{Target scales proportional to surviving mass}
At each nonterminal node of the retained tree give child $u$ its probability $p_u=S_u/S_v$; these sum to one as exactly the maximizing class remains. In a target parent cube normalize the side to one. Define
\[
 w_u=\tfrac12(p_u+m^{-n}),\qquad
 b_u=\max\{2^{-q}:q\in\mathbb N\cup\{0\},\;2^{-qn}\le w_u\}.
\]
The dyadic lengths satisfy $\sum_u b_u^n\le\sum_u w_u\le1$, since there are at most $m^n$ children. Place disjoint-interior dyadic cubes of sides $b_u$ in the parent by a fixed algorithm in decreasing order of size: already placed larger dyadic cubes fill whole cells of the current smaller mesh, so if the remaining-volume bound permits the current cube, at least one such cell is free. Shrink each assigned cube by a factor two about its center to obtain the actual target child support cube. These are separated and strictly inside the parent. For $n=1$ use intervals of lengths $b_u$ placed consecutively in the original source order (their total length is at most one), and again shrink each concentrically by half.

The target support side ratio $t_u=b_u/2$ satisfies
\begin{equation}\label{ratio}
 \tfrac18 p_u^{1/n}\le t_u\le\tfrac12,\qquad t_u\ge\tfrac1{8m}.
\end{equation}
By maximality of the dyadic length $b_u\le w_u^{1/n}$, we have $b_u\ge w_u^{1/n}/2$: if $b_u<1$, the next larger choice $2b_u$ fails the upper bound, while $b_u=1$ implies the inequality since $w_u\le1$. Both $w_u\ge p_u/2$ and $w_u\ge m^{-n}/2$ imply the displayed bounds. The separation of two target siblings is at least half the sum of their support side lengths: their original assigned cubes had disjoint interiors and the shrinking introduces margins of one quarter of each assigned side. Along a retained path of length $h$, $\prod p_u=1/S$, since the counts telescope from $S$ to one. Thus its final target support side is at least $l8^{-h}S^{-1/n}$ by \eqref{ratio}. For any two different retained points, the target sibling cubes at the first place their paths diverge contain their respective final cubes. The two siblings have side lengths each at least the lower bound for their descendants, as every subsequent ratio is at most $1/2$. Hence their gap, and thus the gap of the final target cubes, is at least the separation in \eqref{finite}.

\subsection{One map for each finite template}
We justify the ambient realization and uniform distortion. First suppose $n\ge2$. In the unit parent support cube, both the retained source child cubes and assigned target child cubes are finite families of mutually disjoint closed interior cubes with positive margins. There is an orientation-preserving smooth diffeomorphism of the ambient space, fixed near and outside the parent boundary, taking each specified source cube to its target cube by the prescribed positive similarity on a neighborhood. We construct the diffeomorphism as a finite composition of localized flows.

First shrink each source cube to an arbitrarily small cube of common side length about its center, in disjoint interior neighborhoods, by flows of the vector field $-c(x-x_u)$ multiplied by a smooth cutoff that equals one on a neighborhood of the whole cube and zero outside its chosen neighborhood. Along points of the cube and a smaller neighborhood the flow is precisely the prescribed homothety, since the trajectories stay in the cutoff-one region. The reverse operation for the target cubes will expand very small cubes to the prescribed sizes. 

To move the shrunk centers, pick a group of distinct auxiliary centers in the parent away from all the source and target centers. Move the centers one at a time from the source positions to these temporary positions, and then from there to the target positions. During each move all other current centers are fixed. The complement of finitely many fixed centers in the open cube is polygonally connected in dimension at least two: a polygonal path between the desired endpoints can be detoured away from finitely many points by choosing intermediate points outside finitely many lines. Choose each such path in advance along the move sequence. These finitely many compact polygonal paths have positive clearance from the other centers that are fixed during the respective moves and from the boundary. Take the common shrunk cube small enough relative to all these clearances. Each straight path segment can now be executed by a smooth time-dependent vector field equal to the fixed translation velocity on a neighborhood of the moving small cube and zero outside a narrow moving neighborhood of the path that avoids the other cubes and the boundary. Its time-one flow translates the cube and a neighborhood exactly, since those trajectories stay where the velocity is constant. Concatenate these finitely many smooth transformations and finally apply the inverse target shrinkings. This yields the stated diffeomorphism, with the precise positive similarities on the child neighborhoods.

For $n=1$ use an ambient plane, replacing all intervals by squares centered on the real axis of the same side lengths. The source and target interval order is the same by the packing rule. Shrink the squares to a common very small size using symmetric cutoffs across the real axis. Move the centers simultaneously along their linear interpolations between the source and target positions on the real axis. Adjacent centers retain strictly positive separation throughout, because their difference is the corresponding convex combination of positive source and target differences; they remain inside the parent with positive boundary margin as well. Choose the shrunk sizes below these uniform clearances, and use the sum of time-dependent horizontal-translation vector fields with disjoint moving supports symmetric across the real axis. Then every small square together with a neighborhood of it moves by its prescribed translation, and the ambient diffeomorphism preserves the real axis. Inverse target shrinkings again complete the map. Its restriction is an increasing interval homeomorphism and is a similarity on each source child interval.

For fixed $n,m$ there are only finitely many normalized source configurations from parity pruning and finitely many target configurations: by \eqref{ratio} the dyadic lengths are from a fixed finite list, and the packing rule gives only finitely many arrangements for labeled children from a fixed finite grid. Choose one such smooth template for each possible pairing. We write $d=\max(2,n)$ for the ambient dimension of the smooth extensions. The smooth diffeomorphisms have a bounded common quasiconformal distortion $K(n,m)$ because there are finitely many templates, each equals the identity outside a compact set, and its derivative and inverse derivative are continuous. Templates on unnormalized cubes are obtained by conjugating with similarities.

To form the full finite map, first use the root template. In each retained source child cube it is a similarity onto the designated target cube. The next template is implemented in these similarity coordinates, fixed near the child boundary; iterate to depth $h$. At every point outside the finitely many cube boundaries, at most one executed template contributes a nonsimilarity derivative: if the point lies in a child destined for another transformation, the current map is exactly a similarity there; if it lies outside all children there is no further transformation at that point. Composition with the other similarity factors does not increase the pointwise distortion ratio. Thus the resulting finite smooth ambient diffeomorphism has quasiconformal distortion at most the single constant $K(n,m)$ for every depth. In dimension $d\ge2$ such a global quasiconformal map of Euclidean space is quantitatively quasisymmetric, with distortion control depending only on $d,K$ (see the classical formulation surveyed in \cite[Section 2]{Tyson}). Restrict this conclusion to the real axis if $n=1$. In all cases the map is the identity near the root boundary and outside it; by the construction its final retained source cubes are each taken to the prescribed target ones by similarities. Lemma~\ref{tree} follows.

\subsection{Disjoint and nested compositions}
We use two extensions of the construction, preserving a common quasisymmetry control.

First suppose countably many pairwise disjoint closed root cubes lie in a bounded region and their diameters tend to zero. In each cube use an arbitrary finite map from Lemma~\ref{tree}, and leave the rest of the space fixed. The maps agree with the identity near their root boundaries. Finite subcollections have the same pointwise ambient quasiconformal distortion bound: the supports are disjoint, so each point meets at most one such finite root map. They and their inverses converge uniformly, since adding later disjoint roots changes any value by at most the largest diameter of the added cubes, and the same is true of the inverse maps. The uniform limits are mutually inverse by continuity and uniform convergence, so the limit is a homeomorphism. The common quasisymmetric inequalities pass to the limit on distinct triples. Thus the combined map has the same uniform control.

Second, one may continue the construction recursively inside the final support cubes, starting each time with a smaller root cube in their interior, where the existing map is a similarity. Use the next template in source and target similarity coordinates. Assume that after each successive finite stage the maximum diameters of all cubes in which further maps will be constructed, both in the source and in the target, tend to zero as the stage grows. Later changes remain in these respective cubes, because each inner map is supported there and the current image cube is fixed as a set by inner changes. The source and inverse limit argument is then identical to the preceding one, with source and target diameters respectively controlling inverse and forward tails. A uniform quasiconformal bound holds at every finite stage by the same one-nonsimilarity argument, including the nested smaller root cubes. Hence the resulting limit is globally quasisymmetric with the common control. For $n=1$, the same disjoint or nested construction is performed on the ambient centered squares and restricted to the real axis, so it preserves order and has a common control as well. If later an ambient quasiconformal extension is needed, the uniformly controlled global quasisymmetric limit in dimension $d\ge2$ is quasiconformal by the quantitative equivalence.

\section{Turning finite samples into dimension lower bounds}\label{sec:bounds}
For a finite $r$-separated sample of $N$ points in the core of a root cube of side $l$, use the minimal positive integer $h$ satisfying Lemma~\ref{tree}. Suppose along a sequence with $L\to\infty$ we have
\[
 \log N\ge sL-o(L),\qquad \log(l/r)\le L+O(1).
\]
Then $h\le L/\log m+O_{n,m}(1)$ by its definition. From the count and distance estimates of the lemma, the $S$ surviving points satisfy
\begin{equation}\label{logs}
 \log S\ge\sigma L-o(L),\qquad
 \text{image gap}\ge l8^{-h}S^{-1/n}.
\end{equation}
Their images lie inside the same root cube; choose outer radius $C_n l$ centered at one of its sample images and inner radius one quarter of the gap. The number of inner balls needed is at least $S$ because the diameter of each such ball is less than the gap. The logarithm of the scale ratio is at most $\log S/n+\kappa L+O_{n,m}(1)$, by the definitions of $h$ and $\kappa$. Thus if one common global map realizes these tests on the whole sequence, its image Assouad dimension is at least
\[
 \liminf\frac{\log S}{\log S/n+\kappa L+O(1)}
       \ge\left(\frac1n+\frac\kappa\sigma\right)^{-1}=D_0.
\]
Indeed $\log S/L$ has lower limit at least $\sigma>0$ and the ratio is increasing in this quantity for positive $\kappa$. The scale ratios tend to infinity as required, since $S\to\infty$.

For upper box estimates, if instead the absolute image gap is at least $c e^{-\alpha L}8^{-h}S^{-1/n}$ with fixed positive $c$, the logarithm of the reciprocal inner radius is at most $\log S/n+(\kappa+\alpha)L+O(1)$. The same argument gives upper box dimension at least $D_\alpha$ from the sequence, since the chosen inner radii tend to zero (use the lower-bound gap as the chosen scale and $S\to\infty$). A multiplicative image scale $e^{-o(L)}$ can be absorbed as an $o(L)$ term, yielding the corresponding $D_0$ absolute estimate. We apply these estimates to the global homeomorphisms in Sections~\ref{sec:boxassouad} and~\ref{sec:packing}.

\section{Upper box dimension and Assouad dimension}\label{sec:boxassouad}
\subsection{Concentration and absolute-scale amplification}
Let $E$ be bounded with $\Bdim E>s>0$. There exists a point $x\in\overline E$ at which every neighborhood $E\cap B(x,\delta)$ has upper box dimension greater than $s$. Otherwise for each point of the compact closure choose a ball with local dimension at most $s$. A finite subcover would contradict the upper box dimension of $E$, by its finite stability: covering a finite union by the sum of the covering counts gives the maximum of the finitely many dimension values. Translate the concentration point to zero.

Fix $0<\delta<1$. In $E\cap B(0,\delta)$ there are, at arbitrarily small $r$, at least $r^{-s}$ mutually $r$-separated points. Indeed, a maximal $r$-separated subset covers the local set by radius-$r$ balls, and the positive strict dimension bound gives arbitrarily small scales with that many needed balls. A maximal finite subset exists because the local set is bounded, and the separation bound imposes a finite upper packing count. Write $L=\log(1/r)$ and let $N$ be the number of sample points, so $\log N\ge sL$.

After removing at most one point inside $B(0,r/4)$, partition the sample into annuli
\[
 v\le |x|<2v,\qquad v=(r/4)2^i,\quad i\ge0.
\]
There are at most $C(1+L)$ annuli meeting the sample because $|x|<\delta<1$. Retain a densest annulus, then cover it by a fixed number depending only on $n$ of core cubes of side $l=v/(10\sqrt n)$, whose support cubes lie in $v/2<|x|<3v$. Such a cover follows by scaling a finite cover of the compact unit annulus with cubes centered on the annulus; the side choice guarantees the stated containment. Retain one of these cores with the largest sample count. The loss is at most a factor $C_n(1+L)$ and one removed point, so for this root sample
$\log N_{\mathrm{root}}\ge sL-o(L)$ as $L\to\infty$. Its side satisfies $l\le1$ and $\log(l/r)\le L+O_n(1)$, and the annulus radius has $v\ge r/4$.

For the next sample choose a relative neighborhood of zero of radius smaller than $v/10$, and again choose $r$ sufficiently small as above with $L$ tending to infinity. The resulting root cube lies in the annulus of its chosen sample and has maximum radius below $3v_{\mathrm{next}}\le3\delta_{\mathrm{next}}<3v/10$, so it is disjoint from the previous cube and from all earlier cubes by induction. Their diameters tend to zero and they avoid the origin. Applying Lemma~\ref{tree} in each of these pairwise disjoint roots and combining them by Section~\ref{sec:tree} gives one global quasisymmetric map $\Phi$, fixed near infinity. Each finite sample realizes \eqref{logs}, but the outer scale $l$ can be small. Compose once, after forming $\Phi$, with the radial power map $T_\alpha(x)=|x|^{\alpha-1}x$ for $x\ne0$, $T_\alpha(0)=0$, with $0<\alpha<1$. It is a global quasiconformal homeomorphism in all ambient dimensions $d\ge2$: outside zero its radial stretch is $\alpha|x|^{\alpha-1}$ and all tangential stretches are $|x|^{\alpha-1}$, giving a fixed distortion ratio, and the derivative's $d$-power is integrable near zero since the radial integral is comparable to $\int_0^1 t^{d\alpha-1}\dd t<\infty$. The map and its inverse are continuous at zero, so the distortion bound extends across that single point. For $n=1$ restrict the planar radial map to the real axis, preserving order.

Since the original root is unchanged as a set under $\Phi$, its image sample points have radii at most $3v$. The inverse power map is $T_\alpha^{-1}(w)=|w|^{1/\alpha-1}w$, with radial and tangential stretches $\alpha^{-1}|w|^{1/\alpha-1}$ and $|w|^{1/\alpha-1}$ away from zero. Both are at most $\alpha^{-1}(3v)^{1-\alpha}$ on $|w|\le (3v)^\alpha$; continuity and integration along line segments (splitting at zero if necessary) give that Lipschitz constant. Applied to the image of each pair this gives
\[
 |T_\alpha(\Phi(x))-T_\alpha(\Phi(y))|\ge\alpha(3v)^{\alpha-1}|\Phi(x)-\Phi(y)|.
\]
Combining $l\asymp_n v$, the finite tree gap and $v\ge r/4=e^{-L}/4$, the new sample separation is at least $c_{n,\alpha}e^{-\alpha L}8^{-h}S^{-1/n}$. Section~\ref{sec:bounds} proves $\Bdim(T_\alpha(\Phi(E)))\ge D_\alpha$. The composition uses the power map exactly once, so the common quasisymmetry control depends only on $n,m,\alpha$. Moreover before this radial power is applied the very same finite samples and relative-scale estimates already show $\Adim(\Phi(E))\ge D_0$ whenever the box hypothesis holds.

\subsection{Relative local scales for the Assouad dimension}
Suppose first that $E$ is bounded and $\Adim E>s$. There are balls $B(x_j,R_j)$ with centers in $E$ and $r_j$-separated samples of $N_j$ points therein such that
\[
 L_j=\log(R_j/r_j)\to\infty,\qquad
 \log N_j\ge sL_j-o(L_j).
\]
Indeed fix $s_1$ strictly between $s$ and $\Adim E$. Failure of the exponent $s_1$ covering inequality means arbitrarily large ratios of covering number to $(R/r)^{s_1}$; because Euclidean packing gives a uniform upper bound at bounded scale ratios, the selected ratios $R/r$ tend to infinity. A maximal $r$-separated set covers by radius-$r$ balls and has cardinality at least the covering number. Thus the samples can even be taken with $\log N_j\ge s_1L_j$ after passing to a suitable sequence. We may take $R_j$ bounded above by a fixed multiple of the diameter of $E$, shrinking unnecessarily large balls to contain their samples; this can only reduce the outer-inner scale ratio, and because $N_j\to\infty$ the reduced ratio still tends to infinity by Euclidean packing. These arguments also cover the convention taking all centers in the ambient space, after recentering at a sample point and doubling the radius.

If a subsequence of $R_j$ is bounded below by a positive constant, then $R_j\asymp1$ along that subsequence, so $\log(1/r_j)=L_j+O(1)$. Because the sample counts satisfy $\log N_j\ge s_1L_j$ and radius-$r_j/3$ balls contain at most one sample point, $\Bdim E\ge s_1>s$. The construction of the previous subsection before its final radial power gives a single $\Phi$ with relative dimension estimate $\Adim \Phi(E)\ge D_0$, as desired.

Otherwise, passing to a subsequence, $R_j\to0$ and since $E$ is bounded the centers $x_j$ converge to a point of its closure. Translate that point to zero. We show how to extract from these samples closed root cubes avoiding zero and tending toward it, with only subexponential count loss and the desired relative scale bound.

If $|x_j|>8R_j$, cover $B(x_j,R_j)$ by a fixed number depending only on $n$ of core cubes of side $l_j=R_j/(10\sqrt n)$ and choose the most populated. Their support cubes, centered inside the closed ball, avoid zero because $|x_j|-R_j$ exceeds their half-diagonal. The logarithmic count loss from the covering is bounded and $\log(l_j/r_j)\le L_j+O_n(1)$. If $|x_j|\le8R_j$, every sample point lies within $9R_j$ of zero. Discard at most one point from $B(0,r_j/4)$ and subdivide the remaining points into annuli with dyadic radii starting at $r_j/4$ and ending at $9R_j$. There are at most $C(1+L_j)$ annuli, and each annulus has the same bounded-cardinality core cover as above with $l_j$ comparable to its radius. Choose the most populated annulus and then the most populated core. This loses only one point and a factor $C_n(1+L_j)$, since $N_j$ grows exponentially; in particular the retained core satisfies
$\log N_j^{\mathrm{core}}\ge sL_j-o(L_j)$ and
$\log(l_j/r_j)\le L_j+O_n(1)$.
Its support cube avoids zero by the annular containment, and its side is bounded by $C_nR_j$.

In both cases these support cubes approach zero in an absolute sense because their centers and diameters do. Each is compact and avoids zero, so recursively choose a subsequence with every new cube closer to zero than the positive minimum distance of all preceding cubes from zero. The selected cubes are then pairwise disjoint, in a bounded region and with diameters tending to zero. Lemma~\ref{tree} and the disjoint combination in Section~\ref{sec:tree} now give a single global map realizing all their finite tests. Using \eqref{logs} in relative scales proves $\Adim f(E)\ge D_0$ with uniform control independent of the samples and $E$. This proves the bounded Assouad case.

\subsection{Inversion and unbounded sets}
We first verify the needed invariance of the full Assouad dimension under inversion about an excluded point, even when the set approaches the pole or infinity. Write
\[
 I_b(x)=(x-b)/|x-b|^2
 \qquad (x\ne b).
\]
Its exact distance formula is
$|I_b(y)-I_b(z)|=|y-z|/(|y-b|\,|z-b|)$.
Suppose a separated sample as above lies in $B(x,R)$ without the pole $b$, with mutual distances at least $r$ and logarithmic scale ratio $L=\log(R/r)\to\infty$. If $|x-b|\ge2R$, all distances of sample points to the pole lie between $|x-b|/2$ and $3|x-b|/2$. The inverted sample has diameter at most $8R/|x-b|^2$ and minimum separation at least $4r/(9|x-b|^2)$, hence its outer-inner ratio is at most a fixed multiple of $R/r$. If $|x-b|<2R$, all points lie within $3R$ of $b$. Discard at most one in the radius-$r/4$ ball of the pole, and split by dyadic annuli of radii between $r/4$ and $3R$. The factor loss on a densest annulus is at most $C(1+L)$. For its radius $v$ the inverted sample has diameter at most $2/v$ (each image point has norm at most $1/v$) and point separation at least $r/(4v^2)$ by the distance formula. Since $v\le3R$, its scale ratio is again at most a constant times $R/r$. The outer ball may be centered at a sample point in every case.

If the original Assouad dimension is positive, select samples with exponential growth rate as close as desired to that dimension, as in the preceding subsection. The loss $C(1+L)$ has logarithm $o(L)$, so the transformed sample counts and scale ratios imply that the Assouad dimension of the inverted set is at least that of the original set. This argument applies in both directions since inversion is bijective away from the pole and its inverse itself is an inversion composed with translation. In particular it also handles zero dimension, as a positive inverted dimension would imply a positive original one by the reverse argument. Thus inversion preserves the full Assouad dimension on arbitrary sets excluding its pole.

For an unbounded set $E$, if it is dense in $\mathbb R^n$, then its Assouad dimension is $n$ (arbitrarily fine approximate maximal grids in a ball witness the lower bound), so the identity suffices. Otherwise choose $b\notin\overline E$, which has positive distance to $E$. Then $I_b(E)$ is bounded. Apply the bounded Assouad construction to this set, obtaining a boundedly supported global quasisymmetric map $\Phi$ such that $\Adim \Phi(I_b(E))\ge D_0$. Define
\[
 f= I_0\circ(\Phi-\Phi(0))\circ I_b
\]
on the extended Euclidean space, with $f(b)=0$. The composition fixes infinity: as $x\to\infty$, $I_b(x)\to0$, its transformed point approaches $\Phi(0)$, and the final inversion tends to infinity. At $x$ near $b$, since $\Phi$ is the identity near infinity, the expression becomes the inversion of $I_b(x)-\Phi(0)$; writing $u=x-b$, the formula is
\[
 f(b+u)=\frac{u-|u|^2\Phi(0)}{1-2\langle u,\Phi(0)\rangle+|u|^2|\Phi(0)|^2}.
\]
It extends smoothly at $u=0$ with $f(b)=0$ and differential equal to the identity. In ambient dimension $d=\max(2,n)$ these two inversions and the translation are conformal or anticonformal and $\Phi$ has the controlled quasiconformal extension from Section~\ref{sec:tree}. Therefore $f$ extends to a global quasiconformal homeomorphism of the finite ambient space with the same distortion bound as $\Phi$. For $n=1$, take the axis-preserving planar extension and restrict to the real axis; it is increasing, since a real-line homeomorphism is monotone and the above differential at $b$ gives positive derivative there. The global quasisymmetry control follows from the dimension-$d$ bound. By inversion invariance and translation invariance of Assouad dimension, since $0\notin \Phi(I_b(E))-\Phi(0)$ by injectivity and $0\notin I_b(E)$, this map satisfies $\Adim f(E)\ge D_0$. This proves Theorem~\ref{quant} for all Assouad sets.

\section{Recursive construction for packing dimension}\label{sec:packing}
We use the standard countable upper box covering characterization of packing dimension (see Falconer \cite[Equation (38)]{Falconer}):
\begin{equation}\label{packing}
 \Pdim E=\inf_{E\subset\bigcup_i E_i}\sup_i\Bdim E_i ,
\end{equation}
where the covering sets may be taken bounded. Closing each bounded $E_i$ does not change its upper box dimension: a cover of a set by finitely many radius-$r$ balls covers its closure by their closed balls, hence by radius-$2r$ open balls, and the reverse monotonicity is immediate. Thus the covering sets in \eqref{packing} may be taken compact. Packing dimension is countably stable by this formula, by combining covers of each member with dimension costs arbitrarily close to their respective dimensions.

Suppose $E$ is closed with $\Pdim E>s>0$. It is a countable union of intersections with closed balls, all compact. Countable stability gives a compact subset $K\subset E$ with $\Pdim K>s$. If a compact subset of $E$ with that property is given we start directly from it. We extract a compact subset $F\subset K$ with the property that every nonempty relatively open portion has packing dimension greater than $s$. Choose a countable base for the topology of $\mathbb R^n$ and remove from $K$ the union of all relatively open basic portions $U\cap K$ with $\Pdim(U\cap K)\le s$. Their union has packing dimension at most $s$, so the remaining closed subset $F$ is nonempty compact and has packing dimension greater than $s$. If a nonempty relatively open portion $V\cap F$ had packing dimension at most $s$, take a basic set $U\subset V$ meeting $F$. The portion $U\cap K$ is the union of $U\cap F$ and part of the removed set; both would have packing dimension at most $s$. Hence $U\cap K$ would have been removed, contradicting the choice of $U$. This proves the property. In particular every such relative open portion of $F$ has upper box dimension greater than $s$, since upper box dominates packing dimension for bounded sets by \eqref{packing}.

Begin with a support root cube whose core interior meets $F$ and initial map the identity there. Recursively suppose a finite-stage construction has a collection of active source and target support cubes, each containing a point of $F$ in its source interior and mapped to its corresponding target by a similarity. In each active cube choose a smaller root cube centered at a point of $F$ in its interior, contained strictly in the active cube and of side at most half the active cube's side. Thus its core interior intersects $F$ and the current map is a similarity on the new root. Start a new finite sampling test in that core interior portion of $F$, which has upper box dimension greater than $s$ by the property above. For arbitrarily large $L$ one can select at least $e^{sL}$ mutually $e^{-L}$-separated points, as in the upper box case. If the new root's source and image sides are $l,l'$ respectively at stage $j$, require
\begin{equation}\label{fast}
 L> j(1+|\log l|+|\log l'|).
\end{equation}
Take $L$ large enough also that the pruning count $S$ in the finite tree lemma is at least two. This is possible since minimal allowed depth is bounded by $(L+\log l)/\log m+O_{n,m}(1)$, and $\sigma>0$ ensures exponential retained growth for any fixed root. Apply the lemma inside this similarity root. The new final support cubes contain the retained sample points of $F$ in their interiors and are mapped by similarities onto their assigned target cubes. Make every such terminal cube active for the next stage, in every one of the finitely many active branches. The target geometry is scaled by the pre-existing similarity, so the final gap at this stage is at least
\begin{equation}\label{packgap}
 l'8^{-h}S^{-1/n},\qquad \log S\ge\sigma L-o(L)
\end{equation}
along successive stages, since \eqref{fast} gives both $|\log l|/L\le1/j$ and $|\log l'|/L\le1/j$; the depth bound is $h\le L/\log m+o(L)$ and the absolute target scale contributes only $o(L)$ in the logarithm. This is the estimate from Section~\ref{sec:bounds}.

At each stage there are finitely many cubes. Their maximum source and target diameters both tend to zero: the next root is at most half the preceding support side in source coordinates, hence also at most half its image side, and the subsequent target and source child scales have contraction ratios at most $1/2$ or $1/m$ respectively. Therefore the nested map construction of Section~\ref{sec:tree} converges to a single global quasisymmetric homeomorphism.

Consider the compact set $F'$ given by the intersection over stages of the unions of the retained active support cubes. These are decreasing nonempty finite unions of closed cubes in the original root, so the intersection is nonempty compact, and every active cube has a point of $F'$ by the same nested intersection property restricted to its descendants. Also $F'\subset F$: every active cube contains an actual point of closed $F$, and the maximum diameter tends to zero. Past target cubes remain fixed as sets at every later stage, so every corresponding target cube contains a point of $f(F')$, even though the initially retained sample points themselves may subsequently move within it.

For any nonempty relative open portion $O$ of $f(F')$, choose a point there. Along one of its nested cube paths, take an active target cube sufficiently small that the entire part of $f(F')$ within the cube lies in $O$ (the whole cube lies within an ambient open neighborhood representing $O$ at that point). Now consider arbitrarily late stages along this branch, all contained in this earlier cube. Each new finite test inside a root gives $S$ final target cubes, each containing a point of $f(F')\cap O$, with the mutual separation lower bound \eqref{packgap} for entire cubes unchanged by all later refinements. By \eqref{fast} we have $|\log l'|/L\le1/j\to0$. The absolute-gap estimate of Section~\ref{sec:bounds} therefore gives $\Bdim O\ge D_0$ for every nonempty relatively open portion of $f(F')$.

Take any countable bounded cover of $f(F')$, replacing its members by compact closures without changing their upper box dimensions, as noted after \eqref{packing}. Their intersections with $f(F')$ are closed in that nonempty compact space; by the Baire category theorem at least one has nonempty relative interior. Its upper box dimension is at least that of the corresponding nonempty relative open portion, hence at least $D_0$. As this holds for every such cover, \eqref{packing} gives $\Pdim f(F')\ge D_0$. Monotonicity and $F'\subset E$ prove $\Pdim f(E)\ge D_0$, completing the packing case of Theorem~\ref{quant}.

\section{Completion and further dimensions}\label{sec:completion}
Given any real target $t<n$ and a fixed $s$ strictly between zero and the initial dimension, choose the base $m$ sufficiently large that $\sigma=s-n\log2/\log m>0$ and that $D_0>t$. This is possible since $\sigma\to s>0$ and $\kappa\to0$ as $m\to\infty$. For the upper box case then choose $\alpha>0$ sufficiently small that $D_\alpha>t$. Theorem~\ref{quant} yields a map with image dimension larger than $t$ in the appropriate case, and the ambient Euclidean dimension bound is $n$. Taking $t\uparrow n$ proves Theorem~\ref{main}. Each target $t<n$ uses a fixed base $m$ and, in the upper box case, a fixed power exponent $\alpha>0$. The Assouad and packing constructions use no radial power map.

For Corollary~\ref{spectra}, recall the upper (regularized) Assouad spectrum convention: for each $\theta>0$ the covering inequalities are required for $0<r\le R^{1+\theta}<R<1$, with a constant depending on $\theta$. This is equivalent to the common spectral parameter $1/(1+\theta)\in(0,1)$. The quasi-Assouad dimension is the limit of these critical exponents as $\theta\downarrow0$. For bounded $E$, upper box dimension is a lower bound for each such regularized spectrum, hence for the quasi-Assouad dimension, by covering $E$ with finitely many fixed-radius balls and taking $r$ sufficiently small. Conversely each spectrum is at most full Assouad dimension. If $\Bdim E=0$, then for every $\varepsilon>0$, $N_r(E)\le C_\varepsilon r^{-\varepsilon}$ at sufficiently small radii. Whenever $r\le R^{1+\theta}$,
\[
 \log(1/r)=\log(R/r)+\log(1/R)
       \le(1+1/\theta)\log(R/r).
\]
Thus the global box bound yields the local spectral covering estimate with exponent $\varepsilon(1+1/\theta)$, for every $\varepsilon>0$ and fixed $\theta$. All regularized spectra are zero, and therefore also their quasi-Assouad limit is zero. Hence positivity of any of these dimensions on a bounded set implies positive upper box dimension. The upper box transformation already gives image upper box dimension exceeding any prescribed $t<n$, simultaneously forcing each of the other dimensions to exceed $t$. This proves the corollary.

With the alternative local convention $\sup_{R>0}\Bdim(E\cap B(0,R))$ for an unbounded set, positivity gives a bounded piece of positive upper box dimension. Its image remains bounded, so the corresponding supremum is again $n$. The optimal increase subject to a prescribed quasisymmetry control is a separate quantitative question.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}